\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,geometry,url}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{Six voters force the no-show paradox for Condorcet extensions with six alternatives}
\author{Jared Bumgardner\thanks{ORCID: 0009-0004-4702-9035. Contact: \texttt{jared6600cc@gmail.com}}}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
A voting rule has the no-show paradox if some voter would get a better result by staying home. Let $n(m)$ be the smallest number of potential voters for which no rule that always elects the Condorcet winner can avoid this paradox with $m$ alternatives. The best bounds we found for six alternatives were $5\le n(6)\le 8$. We show $n(6)=6$, and $n(m)\le 6$ for every $m\ge 6$. The upper bound has a four-step proof by hand, also checked in Lean. The lower bound rests on a rule given by tables and checked by computer. The results were found by an AI system. The author has worked through the four-step proof, checked its renaming step by hand and read the Lean theorem statement against the paper's. No mathematician has reviewed them.
\end{abstract}

\section{Introduction}
Moulin \cite{moulin} showed that no Condorcet extension satisfies participation once there are at least four alternatives and enough voters. Brandt, Geist and Peters \cite{bgp} proved $n(4)=12$. In 2026, Sunil \cite{sunil} showed $n(5)\le 9$ and Cannon \cite{cannon} showed $n(5)\ge 9$. For six or more alternatives Eckersley \cite{eckersley} showed $n(m)\le 8$ and asked whether seven voters already suffice with six alternatives. With the lower bounds recorded by Cannon \cite{cannon} this left $5\le n(6)\le 8$ and $4\le n(m)\le 8$ for $m\ge 7$.

\begin{theorem}
$n(6)=6$, and $n(m)\le 6$ for every $m\ge 6$.
\end{theorem}
So the answer to Eckersley's question is yes. For $m\ge 7$ the theorem and the lower bound recorded by Cannon \cite{cannon} give $4\le n(m)\le 6$, and we do not settle the value here.

\section{Setting}
There is a fixed pool of voters and a set of alternatives. An election gives a strict ranking for each voter in a nonempty subset of the pool. A rule picks one winner in each election and may treat voters differently. It is a \emph{Condorcet extension} if it picks the alternative that beats every other one in a strict majority comparison, whenever there is one. It satisfies \emph{participation} if, whenever a voter joins an election, that voter ranks the new winner at least as high as the old one. Ballots below are written best first.

\section{Six voters are enough}
\begin{lemma}
With six alternatives, no Condorcet extension satisfies participation for a pool of six voters.
\end{lemma}
\begin{proof}
Suppose a rule $F$ does. Call the alternatives $a,\dots,f$ and take these ballots.
\begin{center}
\begin{tabular}{lcccccc}
\toprule
voter & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
ballot & \texttt{adcfbe} & \texttt{beadcf} & \texttt{cfbead} & \texttt{eadcbf} & \texttt{fbeacd} & \texttt{dcfbae}\\
\bottomrule
\end{tabular}
\end{center}
Voter 6 also has a second ballot, $6'=\texttt{eadbcf}$. We show that when voters 1 to 6 cast the ballots in the table, the winner is neither $a$ nor $e$.

\emph{Step 1.} In the election of voters $1,4,6'$, two of three rank $e$ first, so $e$ wins. Voter 2 joins, so the winner is in $\{b,e\}$. Voter 5 joins, so it is in $\{f,b,e\}$. Voter 3 joins, so the election $\{1,2,3,4,5,6'\}$ has its winner in $\{c,f,b,e\}$.

\emph{Step 2.} In $\{2,3,4,5,6'\}$, $b$ beats every other alternative by at least 3 to 2, so $b$ wins. Voter 1 ranks $b$ above $e$, so $e$ cannot win when voter 1 joins. Hence the winner of $\{1,\dots,5,6'\}$ is in $\{b,c,f\}$.

\emph{Step 3.} Let $w$ be the winner of $\{1,\dots,5\}$. Voter $6'$ joins and the winner moves into $\{b,c,f\}$. Since $6'$ ranks $e,a,d$ above all of $b,c,f$, we get $w\in\{b,c,f\}$.

\emph{Step 4.} Now voter 6 joins $\{1,\dots,5\}$ with \texttt{dcfbae}. The new winner is ranked at least as high as $w$, so it is in $\{d,c,f,b\}$. In particular it is neither $a$ nor $e$.

\emph{Symmetry.} The renaming $a\to b\to c\to a$, $d\to e\to f\to d$ turns the six ballots of the table into the same six ballots, held by other voters. Since $F$ may treat voters differently, we apply Steps 1 to 4 again with the renamed ballots assigned to the voters who now hold them. The same argument then shows that the winner of the same election is neither $b$ nor $f$, and, after renaming once more, neither $c$ nor $d$. In the second run, voters $2,3,1,5,6,4$ play the roles of $1,\dots,6$, and voter 4's second ballot is \texttt{fbecad}. In the third, voters $3,1,2,6,4,5$ play them, and voter 5's second ballot is \texttt{dcfabe}. No winner remains.
\end{proof}

The next lemma follows from \cite[Lemma 1]{bgp}; we include a short proof.
\begin{lemma}
If no Condorcet extension satisfying participation exists with alternatives $A$, none exists with alternatives $A\cup Z$, for the same pool.
\end{lemma}
\begin{proof}
Given such a rule on $A\cup Z$, put $Z$ at the bottom of every ballot of an election on $A$, in a fixed order. With one voter the rule picks that voter's favourite, which lies in $A$. Every election on $A$ is reached from a one-voter election by adding voters one at a time. A voter who joins ranks every member of $Z$ below every member of $A$, so by participation the winner stays in $A$. A Condorcet winner among $A$ still beats every member of $Z$ unanimously, and participation is inherited. So this is a Condorcet extension on $A$ satisfying participation.
\end{proof}

A rule for a larger pool restricts to a rule for any smaller pool, so impossibility for six voters gives impossibility for more. With the two lemmas, $n(m)\le 6$ for all $m\ge 6$.

\pagebreak
\section{Five voters are not enough}
\begin{lemma}
With six alternatives there is a Condorcet extension satisfying participation for a pool of five voters.
\end{lemma}
\begin{proof}[Proof (by computer)]
For each election with at most four voters we give a set of allowed winners. The sets do not depend on which voters cast the ballots, and they commute with renaming the alternatives. With one voter the set is the favourite. With two it is the Condorcet winner if there is one, and otherwise all alternatives with the best Borda score. For three and four voters the sets are stored in tables, indexed after renaming so that one ballot is \texttt{abcdef} (the byte layout is in the repository's README). A C++ program checks, for every election with two to four voters, that the set is nonempty and is the same whichever ballot is renamed to \texttt{abcdef}; that it is exactly the Condorcet winner when there is one; and that when any voter is removed, that voter ranks every allowed winner of the larger election at least as high as every allowed winner of the smaller one. So every choice of one winner from each set satisfies both conditions for up to four voters. For five voters the program checks that each election has an alternative that every voter ranks at least as high as every allowed winner of the four-voter election without them, and that the Condorcet winner, if there is one, is such an alternative. By the symmetry it is enough to check the $\binom{723}{4}=11{,}290{,}989{,}780$ elections in which one ballot is \texttt{abcdef}, counted up to the order of the other four ballots. A second program, written separately, repeats all checks. Neither finds a failure. The rule restricts to any smaller pool, so $n(6)\ge 6$, and with the six-voter bound above, $n(6)=6$.
\end{proof}

\section{Verification}
\texttt{NoShow6.lean} proves in Lean 4, with no imported libraries, that for every $m\ge 6$ no Condorcet extension on $m$ alternatives satisfies participation for a pool of six voters. It does not use the symmetry: the three cases are written out, with the extra alternatives placed below the six. The five-voter rule is not formalized. Proof, tables and programs are at \url{https://github.com/jared6600cc/no-show-six-voters}.

\section*{Use of AI}
The AI system Claude (Anthropic) found the proof and the rule, wrote the Lean file and the programs, ran the computations, searched the literature and drafted this text, at the author's request. A separate Claude session checked both halves. The author worked through the four-step proof of the upper bound and checked by hand that the renaming gives back the same six ballots. The author also read the Lean statement of the theorem and its main definitions against this paper. No mathematician has reviewed this work. Human understanding: some parts of this work have been checked and understood by the author.

\pagebreak

\end{document}